\documentclass[11pt,oneside]{article}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.65in,centering,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{RGB}{18,63,84}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One bit of a mixed discriminant and worst-case parity},pdfauthor={David Ganz}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\PP}{\oplus\mathsf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\AM}{\mathsf{AM}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\TI}{\mathsf{3TI}}

\newcommand{\eps}{\epsilon}
\newcommand{\link}[2]{\href{https://doi.org/#1}{#2}}
\title{\bfseries\color{ink}One bit of a mixed discriminant\\and worst-case parity}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $H$ be the squarefree coefficient of the determinant of a pencil of $n$ matrices of order $n$ over $\F_{2^s}$, where $s=\Theta(n)$. For any fixed decision oracle $\OO$, randomized polynomial-time prediction of one prescribed nonzero binary linear bit of $H$ on uniform inputs with inverse-polynomial advantage is equivalent to $\PP\subseteq\BPP^{\OO}$. A direct reduction recovers the whole value on every input using predictor calls at the same side length and over the same field. Each call has a uniform input. The successful functional and the sign of the correlation may both be unknown.

The reduction lists possible vectors of answers to many evaluations at once. A linear relation common to all listed vectors keeps the expansion into minors short. Under a linear bound on random bits and uniformity across field degrees, a single string suffices for all targets simultaneously, with fewer than $2^{\eta sn^3}$ exceptional strings of length $sn^3$ for any fixed $0<\eta<1$. We also give a deterministic conversion from mean squared conditional correlation to signed advantage, using pairs of scalar multiples of the last slice.
\end{abstract}

\section{The prediction problem}

Let $K$ be a field of characteristic two and $T=(T_1,\ldots,T_n)$ a list of $n$ matrices in $K^{n\times n}$. We call $T$ a cube of side $n$. Its mixed discriminant in the coefficient convention is
\begin{equation}\label{eq:H}
 H(T)=[x_1\cdots x_n]\det\left(\sum_{i=1}^n x_iT_i\right)
      =\sum_{\sigma,\tau\in S_n}\prod_{i=1}^n T_{i,\sigma(i),\tau(i)} .
\end{equation}
The variables are formal. The determinant expansion selects every row, column and slice once, and permutation signs disappear. There is no division by $n!$. Over $\F_2$ this counts perfect matchings of a tripartite triple system modulo two. The corresponding two-part count is a determinant, computable by elimination.

Fix $K=\F_{2^s}$ in an explicit binary basis and a nonzero binary linear functional $\ell$ on $K$. We ask for the bit $\ell(H(T))$. A prediction is scored on the whole space of $2^{sn^3}$ cubes, with independent uniform entries, and must return a bit on every input. Its signed advantage is
\[
 \Delta(B,\ell)=\Pr_{T,\omega}[B(T,\omega)=\ell(H(T))]-\tfrac12 ,
\]
where $\omega$ denotes independent fair coins. The functional is fixed before $T$ is sampled.

For perspective, write $T=(X,Y)$ with $Y$ the last slice. Then $H(X,Y)=C_X(Y)$ for a linear form $C_X$ over $K$. The best constant prediction has advantage
\[
 \tfrac12\Pr_X[C_X=0]\le \frac{n-1}{2|K|}.
\]
Indeed a nonzero form maps a uniform input to a uniform field element. The coefficient of $Y_{nn}$ is a nonzero polynomial of degree $n-1$, as seen on the first $n-1$ diagonal matrix units. The root bound follows by induction on the number of variables, charging a vanishing leading coefficient and then the roots in the final variable. Thus a positive advantage alone can be much weaker than the prediction guarantee below.

\subsection{Statements and conventions}

An explicit finite binary field is specified by its monic irreducible polynomial and polynomial basis, or by a binary basis and multiplication table, with the promise of a valid field. Arithmetic, inversion and binary linear algebra have polynomial bit cost. We count the total length of all oracle queries as part of polynomial time. A fixed decision oracle $\OO$ returns one bit per query. The class $\PP$ consists of languages recognized by the parity of the number of accepting witnesses of a polynomial-time verifier, with a fixed polynomial witness length. This class uses no oracle.

\begin{thm}[Prediction and parity]\label{thm:class}
Fix any family of fields $K_n=\F_{2^{s(n)}}$ with $s(n)=\Theta(n)$, and nonzero binary linear functionals $\ell_n$, both constructible in polynomial time from $1^n$. For every fixed $\OO$ the following are equivalent.
\begin{enumerate}
\item A randomized polynomial-time algorithm with $\OO$ has $\Delta(B,\ell_n)\ge 1/p(n)$ for some positive polynomial $p$ and every sufficiently large $n$.
\item $\PP\subseteq\BPP^{\OO}$.
\item A randomized polynomial-time algorithm with $\OO$ outputs the exact value of $H$ with probability at least $2/3$ on each cube over every explicitly given finite binary field.
\end{enumerate}
In the first condition one may instead require $|\Delta(B,\ell)|\ge 1/p(n)$ for some nonzero $\ell$ at each side. The functional and the sign need not be supplied to the reduction.
\end{thm}

\begin{thm}[Recovery without changing the side or field]\label{thm:finite}
Let $0<\eps\le 1/2$ be an inverse power of two. Put
\[
 L=32(2/\eps)^2,\qquad \theta=\eps/2,\qquad
 M=1024(L+1)/\theta+1,\qquad D=n(M+1).
\]
Suppose
\[
 |K|\ \ge\ M+512(D+1)(L+1)/\theta^2 .
\]
Given a bit procedure $B$ with $|\Delta(B,\ell)|\ge\eps$ for some nonzero binary linear $\ell$, one can recover $H(A)$ for every cube $A$ of side $n$ over $K$, with error at most $2^{-h}$ for any integer $h\ge1$. The number of calls and the work outside $B$ are polynomial in $n,s,1/\eps,h$. Every scheduled call to $B$ has a marginally uniform cube of side $n$ over $K$ and an independent uniform tape for that call.
\end{thm}

All field sizes in Theorem~\ref{thm:finite} are measured in elements. A polynomial lower bound on the advantage may be rounded down to a dyadic one at a loss of less than a factor of two. No independence between different query inputs is asserted. In the algorithm the tape for a given call is independent of its own input but can be shared with other calls. We assume access to the procedure with its tape as an argument. Independent tapes at the individual calls also work in Theorem~\ref{thm:finite}.

Theorem~\ref{thm:univ} below gives deterministic amplification when the predictor uses only linearly many random bits and works across proportional field degrees. Theorem~\ref{thm:pairs} stays at a single degree and turns correlation of changing sign across prefixes into a signed guarantee. The conditional consequence for ordinary tensor isomorphism is given in Corollary~\ref{cor:ti}.

\subsection{Relation to earlier work}

Amanov and Yeliussizov discuss the mixed discriminant as the order-three instance of Cayley's first hyperdeterminant \cite{AY}. The sign convention is immaterial here. Classical counting hardness for the permanent \cite{V} and mixed discriminants \cite{Gur}, and approximation for positive semidefinite data near the identity \cite{Bar}, concern other arithmetic settings. Indeed if every $T_i$ is symmetric in characteristic two then swapping $\sigma,\tau$ in \eqref{eq:H} cancels all pairs except $\sigma=\tau$, yielding simply $\det((T_{i,j,j})_{ij})$. We allow arbitrary matrices. The matching reduction in Section~\ref{sec:par} is included to justify the parity and size claims explicitly. Parsimonious reductions to three-dimensional matching are known, including the one in \cite[Section 4.2]{TWL}.

The worst-case to average-case argument follows the polynomial interpolation approach of Lipton \cite{Lip} and Gemmell and Sudan \cite{Gem}. Feige and Lund \cite{FL} already treated weak prediction of balanced predicates of a random matrix permanent modulo a large prime. Cai, Pavan and Sivakumar \cite{CPS} obtained randomized worst-case recovery from exact permanent evaluation on an inverse-polynomial fraction of inputs. They interpolate many minors together and use a recursive evaluation at a point where the candidate polynomials disagree. Our elimination uses a different feature of a simultaneous list. A sufficiently long tuple admits a common linear relation among its coordinates even when we cannot identify the correct polynomial. That relation preserves a weighted sum through every step of the recursion.

The conversion from bit predictions to a short list uses the linear-bit principle of Goldreich and Levin \cite{GL}. We implement it by concatenating a Reed--Solomon code with a binary Hadamard code. The ingredients are polynomial list decoding \cite{Sud}, soft-decision multiplicities \cite{KV} and the use of decoding in hardness amplification \cite{STV}. We give explicit bounds because the number of possible answer vectors must stay below the number of requested coordinates. For the deterministic result we also use the extractor of Guruswami, Umans and Vadhan \cite{GUV}. The two-query identity behind the last section is related to linear self-correction \cite{BLR}. There we use only scalar multiples and obtain a separate deterministic estimate at every prefix.

\section{Two list decoders}

Scaling the first matrix by $a$ gives a cube $T^{(a)}$ with $H(T^{(a)})=aH(T)$. We use this operation to read code positions. The first decoder produces a list on a fraction of the input space. The second produces a list of whole vectors.

\begin{lemma}[Polynomial roots]\label{lem:roots}
Given a nonzero $Q(X,Y)$ over an explicit finite binary field and $d\ge0$, one can list all polynomials $f$ of degree at most $d$ with $Q(X,f(X))=0$ deterministically in time polynomial in $d$, the two degrees of $Q$ and the binary field degree.
\end{lemma}
\begin{proof}
Divide out the largest common power of $X$ in the coefficients of $Q$ as a polynomial in $Y$. The specialization at $X=0$ is now nonzero. Take each of its field roots $c$ as a candidate constant coefficient. Substitute $Y=c+XY_1$, divide out the common power of $X$ again, and repeat to find the next coefficient. After $d+1$ steps check each candidate by substitution.

If $c$ has multiplicity $j$, the coefficient of $X^jY_1^j$ before division is nonzero. Every term of $Y_1$-degree greater than $j$ is divisible by $X^{j+1}$. Thus the next specialization has degree at most $j$. The sum of specialization degrees at each level is bounded by the original $Y$-degree. The $X$-degree grows by at most that same bound per step. This also handles repeated factors.

For a nonzero univariate polynomial over $\F_{2^u}$, take its gcd with $Y^{2^u}-Y$ by modular squaring. This leaves the distinct linear factors. Split them by taking gcds with the absolute trace polynomials
$\sum_{j=0}^{u-1}(vY)^{2^j}$ for $v$ in a binary basis, always reducing modulo the factor being split. The trace is a nonzero binary linear functional since its polynomial is nonzero of degree below the field size. For two distinct roots their difference times some basis element has nonzero trace, so these tests separate all the roots.
\end{proof}

\begin{lemma}[Bit decoder]\label{lem:bit}
Under the correlation assumption of Theorem~\ref{thm:finite}, there is a fixed $b\in K^\times$ and a deterministic list construction $\mathcal L(T,\omega)$ with
\[
 |\mathcal L(T,\omega)|\le L,\qquad
 \Pr_{T,\omega}\big[bH(T)\in\mathcal L(T,\omega)\big]\ge\eps.
\]
It uses $O(s^2/\eps^4)$ nonadaptive calls on fixed invertible scalings of $T$, starting the same tape $\omega$ anew at each call. The algorithm needs neither $b$ nor the sign. The field-size assumption is unnecessary here.
\end{lemma}
\begin{proof}
Choose any nonzero binary linear functional $\ell_0$ on $K$. The map
$b\mapsto (z\mapsto\ell_0(bz))$ is an isomorphism onto the binary dual, since multiplication by a nonzero element is onto. Thus the unknown bit is $\ell_0(bH(T))$ for a fixed $b\ne0$.

Set $A=2/\eps$. Choose the least positive integer $u$ with
\[
 h_0=2^u>4A^2 k,\qquad k=\lceil s/u\rceil .
\]
Then $u\ge2$ and $h_0\le8A^2\lceil s/(u-1)\rceil\le16A^2 k$.
Construct the auxiliary field $E$ of size $h_0$ by trying binary monic polynomials of degree $u$ and testing by trial division through degree $\lfloor u/2\rfloor$. This costs polynomial time in $h_0$. Fix a nonzero binary linear functional $\lambda$ on $E$.

Interpret the binary coordinates of $z\in K$ in blocks of $u$ bits, padding with trailing zeros. Use the $k$ blocks as coefficients of a polynomial $P_z$ of degree below $k$ over $E$. The codeword at positions $(x,v)\in E^2$ is
\[
 c_{x,v}(z)=\lambda(vP_z(x)).
\]
By linearity each position equals $\ell_0(a_{x,v}z)$ for a unique computable $a_{x,v}\in K$. No subfield relation is needed.

Run the decoder below twice, once for $B$ and once for its complement. For a nonzero multiplier use the chosen bit procedure on $T^{(a_{x,v})}$, with tape $\omega$, as received symbol $y_{x,v}$. For zero multiplier enter zero in both runs. Choose the favorable sign for analysis. Since each nonzero scaling preserves the uniform measure, the expected signed agreement
\[
 S=h_0^{-2}\sum_{x,v}(-1)^{y_{x,v}+c_{x,v}(bH(T))}
\]
is at least $2\eps$. As $S\le1$, the probability of $S\ge\eps$ is at least $\eps/(1-\eps)\ge\eps$. This expectation only uses the marginals, so fresh independent tapes per position are valid too.

For each $x,w\in E$ put
\[
 \rho_{x,w}=h_0^{-1}\sum_{v\in E}(-1)^{y_{x,v}+\lambda(vw)},
 \qquad r_{x,w}=\lfloor A\max(0,\rho_{x,w})\rfloor .
\]
Character orthogonality gives $\sum_w\rho_{x,w}^2=1$. Seek a nonzero polynomial $Q$ on monomials $X^iY^j$ with $i+kj<h_0$ vanishing to multiplicity at least $r_{x,w}$ at each $(x,w)$. To impose multiplicity $r$, set all coefficients of degree below $r$ in $Q(x+X,w+Y)$ to zero. There are at most
\[
 \sum_{x,w}r_{x,w}(r_{x,w}+1)/2\le A^2 h_0
\]
linear constraints. The rectangle $i<h_0/2$, $j<h_0/(2k)$ gives at least $h_0^2/(4k)>A^2h_0$ monomials, so linear algebra suffices.

For any message $z$ of signed agreement at least $\eps$, the multiplicities along $P_z$ sum to at least $Ah_0\eps-h_0=h_0$. Multiplicity at $(x,P_z(x))$ persists after substitution because $P_z(X)-P_z(x)$ is divisible by $X-x$. Thus $Q(X,P_z(X))$ has degree below $h_0$ and at least $h_0$ roots counted with multiplicity. It vanishes identically. Over $E(X)$ there are at most $\deg_Y Q<h_0/k\le16A^2$ distinct roots. Apply Lemma~\ref{lem:roots}, checking padding and agreement. The union for both signs has size at most $32A^2=L$.
\end{proof}

\begin{lemma}[List interpolation]\label{lem:list}
Let $D,L\ge1$ be integers and $0<\theta\le1$ an inverse power of two. At each of
\[
 J=512(D+1)(L+1)/\theta^2
\]
distinct field elements there is a list of at most $L$ values. All polynomials of degree at most $D$ meeting at least $\theta J$ of the lists can be enumerated in deterministic polynomial time in $J$ and the binary field degree. Their number is at most $512(L+1)/\theta$.
\end{lemma}
\begin{proof}
Set $R=\theta J/2$, an integer. Impose vanishing at the at most $JL$ listed pairs on a polynomial $Q$ supported on $i+Dj\le R$. The rectangle $i\le R/2,\ j\le R/(2D)$ gives at least $R^2/(4D)>JL$ monomials. Take a nonzero solution. For any desired $f$, the polynomial $Q(X,f(X))$ has degree at most $R$ and at least $2R$ distinct roots. Apply Lemma~\ref{lem:roots} and filter by agreement. Over the rational function field the number of roots is bounded by $R/D\le512(L+1)/\theta$.
\end{proof}

\section{Eliminating terms without choosing the true row}\label{sec:elim}

Suppose an algorithm on an ordered tuple of $M$ cubes $C_i$ of side $n$ returns fewer than $M$ rows in $K^M$, including
\begin{equation}\label{eq:row}
 b\big(H(C_1),\ldots,H(C_M)\big)
\end{equation}
for some $b\ne0$. We allow repeated cubes. The rows have a nonzero common right null vector $v$, giving $\sum_i v_iH(C_i)=0$ by cancellation of $b$. Even a list containing only the zero row works when all true values vanish.

\begin{lemma}[Weighted elimination]\label{lem:elim}
If such lists are available on every tuple, every value at side at most $n$ can be evaluated with at most $Mn^3$ adaptive list calls and polynomial extra work in $M,n,s$.
\end{lemma}
\begin{proof}
Maintain a weighted sum of values on cubes of the same side, starting with the desired cube at weight one. At side $r>1$ expand each term by
\[
 H(C)=\sum_{j,k=1}^r C_{1jk}H(C_{\widehat1,\widehat j,\widehat k}),
\]
deleting the three indicated indices. This is \eqref{eq:H} grouped by the triple at the first slice. Whenever at least $M$ terms remain, take any $M$ and pad their cubes to side $n$ by adding isolated diagonal ones. Each new index forces its own triple, so the values are unchanged. Find $v$ as above and choose $i$ with $v_i\ne0$. Replace the vector of selected weights $w$ by $w-(w_i/v_i)v$. The sum is unchanged and at least one term disappears. Repeat until fewer than $M$ terms remain. The side-one terms are explicit. Each level creates fewer than $Mr^2$ terms, giving the claimed bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
For the selected tuple interpolate entrywise a cube $P_0(X)$ of degree below $M$ taking values $C_i$ at distinct nodes $\alpha_i\in K$. With fresh independent uniform cubes $U,V$, put
\[
 P(X)=P_0(X)+\prod_{i=1}^M(X-\alpha_i)(U+XV).
\]
At any two distinct additional nodes the resulting cubes are independent uniform, since the two evaluations of $U+XV$ determine $U,V$ and the vanishing factor is nonzero. The polynomial $bH(P(X))$ has degree at most $D=n(M+1)$.

Choose $J$ additional nodes as in Lemma~\ref{lem:list}. Run Lemma~\ref{lem:bit} with independent tapes across nodes. The indicators that their lists contain the true scaled values are pairwise independent with expectations at least $\eps$. Their sum has variance at most $J$. Chebyshev's inequality gives failure probability at most $4/(\eps^2 J)<1/4$ for reaching $\theta J$ hits. List interpolation therefore gives at most $(M-1)/2$ polynomials, whose evaluations on the original nodes include \eqref{eq:row} with probability at least $3/4$.

Repeat this tuple procedure independently $8(h+\lceil\log_2(Mn^3)\rceil)$ times. Keep rows appearing in strictly more than half of the lists, counting each row only once per list. Counting row occurrences gives fewer than $M$ surviving rows. The probability of losing \eqref{eq:row} is at most $2^{-h}/(Mn^3)$ by the independent bounded-variable tail bound. Indeed for $r$ repetitions with failure probabilities at most $1/4$, the expectation of $3^{\#\text{failures}}$ is at most $(3/2)^r$, giving a tail at $r/2$ of at most $(\sqrt3/2)^r\le e^{-r/8}$.

Use these lists in Lemma~\ref{lem:elim}. Conditional on any previous transcript each next tuple has the same failure bound, by fresh randomness for the curves and tapes. A union bound proves the error claim. Even on failure we can always take a nonzero null vector, so the cost bound is unconditional. For fixed query marginals reserve the maximum number of tuple calls, using a fixed dummy tuple in unneeded calls, and make every scheduled nonzero scaling query. Each input is uniform conditionally on the history before its tuple, and independent of its tape. The tape can be shared between scalings. This proves the theorem.
\end{proof}

\section{The parity reduction}\label{sec:par}

Three-dimensional matching is a classical decision problem \cite{Karp}. For parity we need control of the number of completions. In particular a multiplicative factor even on one family of inputs could destroy all the information. We use an explicit clause construction with no unused tokens.

\begin{lemma}[Matching counts]\label{lem:3dm}
From a Boolean circuit with declared input bits one can construct in polynomial time a binary cube whose number of perfect matchings is exactly the number of satisfying input strings. Each first slice has at most three ones. Its side is linear in the number of inputs and gates for a bounded fan-in basis.
\end{lemma}
\begin{proof}
Use AND and NOT gates. Write $E(x,y,z)$ for the requirement that the three bits have integer sum one. For each input introduce a complementary bit using $E(x,\bar x,0)$. This also handles unused inputs. A negation exchanges the two names. To construct $z=x\wedge y$, impose
\[
 E(\bar x,a,z),\quad E(\bar y,b,z),\quad E(a,b,\bar u),\quad
 E(u,z,t),\quad E(u,\bar u,0),\quad E(z,\bar z,0).
\]
Indeed $a=x-z$ and $b=y-z$. If either input vanishes then $z=0$. If both are one, $z=0$ would give $a=b=1$, which is forbidden. For the correct $z$ the auxiliary bits are uniquely determined by $u=a+b$ and $t=1-u-z$. Require the output $o$ by $E(o,0,0)$. Constants may be hardwired. All variable occurrences are positive.

For each variable with $d\ge1$ occurrences make vertices $a_i,b_i$ in the first two parts and $t_i,f_i$ in the third, for $1\le i\le d$, private to this variable. Include
\[
 (a_i,b_i,f_i),\qquad (a_i,b_{i+1},t_i)
\]
with cyclic indexing. No other triples use these first two sets of vertices. A perfect matching must take the first choices throughout or the second throughout, by the covering condition on the $b_i$. For $d=1$ the two triples still have distinct last vertices. The first state leaves every $t_i$ available and represents true. The second leaves the $f_i$ and represents false.

Each constraint receives three occurrences. Write their available token pairs locally as $t_j,f_j$, $j=1,2,3$. For a constant create only its available token and omit the other. Add five new vertices in each of the first two parts and two private tokens $d_1,d_2$ in the third. The following array specifies the possible tokens at each row and column, with a dash or an omitted token meaning no triple.
\[
 \begin{pmatrix}
 t_1&f_1&-&-&-\\
 d_1&-&f_2&-&-\\
 -&d_1&t_2&f_2&-\\
 -&-&d_2&-&f_3\\
 -&-&-&d_2&t_3
 \end{pmatrix}
\]
When the first row uses $t_1$, the second column forces the third row to take $d_1$, and rows two, four and five must take $f_2,f_3,d_2$. When the first row uses $f_1$, the first column forces row two to take $d_1$. Row three then takes either $t_2$, forcing $f_3,d_2$ in the last rows, or $f_2$, forcing $d_2,t_3$. Thus exactly one true token is necessary and sufficient and each valid pattern extends uniquely.

For $m$ constraints and $d_*$ variable occurrences, each of the first two parts has size $d_*+5m$. The third has $2d_*+(3m-d_*)+2m$ vertices, the same number. This proves the bijection and the claimed sparsity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:class}]
From a verifier and input, construct the circuit for the verifier on its witness bits by unrolling its polynomially many computation steps. Lemma~\ref{lem:3dm} gives a cube with value in $\F_2$ equal to the required parity. Pad it by isolated diagonal ones if necessary, and view it in the stipulated $K_n$. Both operations preserve the answer. At all sufficiently large $n$ the exponential field size exceeds the polynomial requirement of Theorem~\ref{thm:finite}. We may fix a constant minimum side and pad to it, since this is an existence implication between uniform algorithms. Applying that theorem with $h=2$ proves the second condition, even for unknown functional and sign.

For the reverse direction each coordinate of $H$ over an explicitly presented binary field is a parity language. Guess two permutations by unique fixed-length encodings, reject invalid choices, multiply the indicated entries, and accept when the specified bit of the product is one. Addition in binary coordinates is XOR. With the second condition in force, amplify each coordinate decision to error at most $1/(3s)$ and use a union bound. This proves the third condition. Applying the prescribed functional to the recovered value gives the first.
\end{proof}

\subsection{Ordinary tensor isomorphism}

Write $\TI$ for ordinary isomorphism of dense three-tensors in named slots over an explicitly given finite binary field in a polynomial basis, under three independent invertible changes of basis. The dimensions may differ between slots. Reject malformed or incompatible pairs. Irreducibility of a degree-$s$ modulus is testable by taking gcds with $X^{2^i}-X$ for $1\le i\le\lfloor s/2\rfloor$, using modular squaring. The setting is one of the tensor isomorphism problems studied in \cite{GQ}.

\begin{cor}\label{cor:ti}
If the first condition of Theorem~\ref{thm:class} holds with $\OO=\TI$, then
\[
 \PH=\Sigma_2^p=\Pi_2^p=\AM .
\]
\end{cor}
\begin{proof}
An invertible triple is an NP witness. For the complementary protocol let $G$ be the product of the three linear groups, with order computable by counting ordered bases. On a valid pair $T,T'$ consider the set
\[
 \{(W,g): W\in GT\cup GT',\quad g\in G,\quad gW=W\}.
\]
It has NP membership by a witness for the orbit and has size $|G|$ or $2|G|$ by orbit--stabilizer, the larger size occurring precisely for inequivalent tensors. The set lower bound protocol of Goldwasser and Sipser \cite{GS} puts nonisomorphism in $\AM$. If a larger constant gap is needed, use a fixed Cartesian power.

Simulate a $\BPP^{\TI}$ computation amplified to error $1/10$. Arthur sends its coins, Merlin commits to the answer transcript with witnesses for all positive answers, and Arthur checks all negative answers by fresh parallel $\AM$ tests with error at most $1/(10t)$ each for a query bound $t\ge1$. The verifier reconstructs all queries from the transcript and checks acceptance. On correct outer coins, a fraudulent accepting transcript for a negative instance must include an incorrect answer before the fresh challenges. A false positive cannot pass and a false negative has small acceptance probability. An honest transcript loses at most $1/10$ by a union bound. Constant-round public-coin collapse \cite{BM} puts the simulation in $\AM$, and complementing the outer computation gives the same inclusion in $\mathsf{coAM}$.

Toda's inclusion $\PH\subseteq\mathsf{BP}\cdot\PP$ \cite{Toda} and Theorem~\ref{thm:class} now give $\PH\subseteq\BPP^{\TI}$ by amplification. Finally $\AM\subseteq\Pi_2^p$. To see this last inclusion, let $S$ be the set of public strings admitting an accepting response in a two-message protocol, with completeness and soundness $2/3$ and $1/3$. Repeat in parallel with majority so that for the resulting $r$-bit public string the error $\delta$ satisfies $(r+1)\delta<1$ and $\delta<1/2$. This is possible since error decreases exponentially and $r$ grows linearly in the repetitions. On a yes instance every $r+1$ translates of $S$ have a common point by a union bound. On a no instance uniform independent translations give expected intersection size at most $2^r\delta^{r+1}<1$. Quantify universally over the translations and existentially over a common point and all the responses. This proves the inclusion, and the complementary one follows by duality. The claimed equalities follow.
\end{proof}

The corollary concerns the existence of a predictor with a specific average advantage. It supplies no such predictor from ordinary comparisons and implies no unconditional collapse.

\section{One string for every target}\label{sec:univ}

We change the quantifiers on the predictor for this section only. Use polynomial bases. Say a guarantee holds \emph{throughout the linear regime} if for each $0<c_1\le c_2<\infty$ it holds for every $c_1 n\le s\le c_2 n$ and every presentation for all sufficiently large $n$, with the threshold allowed to depend on $c_1,c_2$. All procedures, polynomial bounds and constants in the resource bounds are common across those ranges. Write $N=sn^3$.

\begin{thm}[Simultaneous amplification]\label{thm:univ}
Fix $\OO$ and a polynomial-time specification of a nonzero binary linear bit for each size and field presentation. The following assertions are equivalent throughout the linear regime.
\begin{enumerate}
\item A deterministic polynomial-time procedure with $\OO$ predicts the specified bit on uniform cubes with inverse-polynomial signed advantage.
\item A polynomial-time procedure with $\OO$ using at most $cN$ fair bits for a fixed $c$ has inverse-polynomial absolute advantage for some nonzero binary linear functional. The functional and sign may depend on the parameters and presentation.
\item For every fixed rational $0<\eta<1$ and fixed polynomial bound $p(n)\ge1$, there is a deterministic polynomial-time evaluator with $\OO$ taking $n,s$, a string $S$ of length $N$ and a target. Fewer than $2^{\eta N}$ strings fail to return the exact value on some target. Targets include all cubes of side at most $n$ over all $\F_2[Z]/(f)$ with $f$ monic of degree $1$ through $p(n)$.
\end{enumerate}
\end{thm}

\begin{proof}
The first assertion gives the second. From the third choose $p(n)=n^2$, which eventually covers every degree in each fixed linear range. Use the input itself as $S$ and as the target. The error is below $2^{-(1-\eta)N}$ for the whole answer, yielding the first assertion.

Assume the second assertion. Increase $c$ to an integer. Let $t$ be the largest power of two at most $\eta s/(8(1+c))$ and put
\[
 F=\F_{2^t},\qquad m=tn^3,\quad r=cm,\quad k=\lfloor\eta N/2\rfloor .
\]
For all sufficiently large parameters in the regime, $t=\Theta(n)$, $m+r\le\eta N/8$ and $k+m<\eta N$. This is where the change in field degree enters. Construct $F$ by successive quadratic extensions. In each field the binary linear map $z\mapsto z^2+z$ has a two-element kernel. Find $a$ outside its image and adjoin a root of $X^2+X+a$. The last generator has degree $t$ over $\F_2$ because every proper subfield is contained in the preceding field. Convert to a polynomial basis by taking powers. Constructing successive multiplication tables and changing bases costs polynomial time.

Run Lemma~\ref{lem:bit} over $F$ with a common dyadic lower bound $\eps$ on the advantage at these parameters, padding the tape to $r$ bits. The set
\[
 G=\{(C,\omega):bH(C)\in\mathcal L(C,\omega)\}
\]
has density at least $\eps$ among $(m+r)$-bit strings. Here $b\ne0$ is fixed for the auxiliary field and side. Membership in $G$ need never be tested.

Use \cite[Theorem 5.12]{GUV} with input length $N$, min-entropy threshold $k$, error $\eps/4$ and output fraction $1/2$. Truncate the output to $m+r\le\lfloor k/2\rfloor$ bits and write
\[
 (R_j(S),\omega_j(S))=\operatorname{Ext}(S,j)
\]
as a cube over $F$ and a tape. For every law on $S$ with all atoms at most $2^{-k}$ and an independent uniform seed $j$, this pair has total variation distance at most $\eps/4$ from uniform. The seed length $a=O(\log(N/\eps))$ lets us enumerate all seeds in polynomial time.

Fix a cube $C$ over $F$ of side $n$. Put $\theta=\eps/2$ and choose a set $Y$ of $J$ distinct nonzero elements, using Lemma~\ref{lem:list} with degree $n$, threshold $\theta$ and list bound $L$ of Lemma~\ref{lem:bit}. Fewer than $2^k$ strings $S$ satisfy
\begin{equation}\label{eq:bad}
 \E_{j,y\in Y}\mathbf 1_G(C+yR_j(S),\omega_j(S))<\theta ,
\end{equation}
where $j$ ranges uniformly over seeds and $y$ independently over $Y$. Otherwise take $S$ uniform on $2^k$ such strings. For each fixed $y\ne0$, the map $(R,\omega)\mapsto(C+yR,\omega)$ preserves uniform measure. Extraction gives expectation at least $3\eps/4$, contradicting \eqref{eq:bad} after averaging over $y$.

Union over $2^m$ cubes excludes fewer than $2^{k+m}$ strings. Fix a remaining string. For every $C$ some seed gives at least $\theta J$ hits. For each seed list-interpolate the values on $C+yR_j(S)$ with its fixed tape. Take the union of constant terms. For every $C$ this list contains $bH(C)$, because one interpolation includes the polynomial $bH(C+XR_j(S))$. Denote the resulting list bound by $L_*=2^a J$.

We now have guaranteed lists at every cube over $F$. Set $M_*=512(L_*+1)+1$. Interpolate a cube through any $M_*$ prescribed cubes at distinct nodes, with degree at most $M_*-1$. Apply Lemma~\ref{lem:list} at additional nodes with degree $n(M_*-1)$, threshold one and list bound $L_*$. On the fixed good string we obtain fewer than $M_*$ candidate polynomials including the true scaled one. At the prescribed nodes this gives \eqref{eq:row}, so Lemma~\ref{lem:elim} evaluates $H$ on every cube of side at most $n$ over $F$.

For a target with $\deg f=u$, lift its entries to binary polynomials of degree below $u$. Its value before reduction has degree at most $n(u-1)$. Evaluate at $n(u-1)+1$ distinct elements of $F$, interpolate, read the binary coefficients and reduce modulo $f$. This uses only the polynomial identity \eqref{eq:H}, so reducible $f$ cause no difficulty. Every choice of target uses the same good string. There is no union bound over target presentations.

All interpolation sizes are polynomial and fit in $F$ eventually. Use a fixed default if a size requirement fails or a final interpolant is nonbinary. On every string the loops, list lengths and linear systems have polynomial bounds. The exceptional set has cardinality below $2^{\eta N}$, as required.
\end{proof}

This evaluator need not recognize a bad string. A target may be chosen using the entire string and the values already returned. Individual predictor inputs in this deterministic construction need not be uniform. Theorem~\ref{thm:class} allows arbitrary polynomial randomness and a single field family, so the simultaneous conclusion cannot simply be read into that theorem.

\section{Signed correlation at a fixed prefix}\label{sec:pairs}

Return to a single field and a single prescribed $\ell$. Let $B$ be a deterministic total bit rule. Define
\[
 Z_B(X)=\E_Y(-1)^{B(X,Y)+\ell(H(X,Y))},\qquad
 a_B=\E_X Z_B(X)^2.
\]
The signed advantage is $\E_X Z_B(X)/2$. Large conditional correlations may cancel in this average. The next construction uses only evaluations at the original prefix, field and side.

\begin{thm}[Pairs of scalar multiples]\label{thm:pairs}
Suppose $n\ge2$ and $M$ is a positive power of two with $|K|\ge M+2$. A deterministic total rule $C$ using $O(M^3)$ nonadaptive calls to $B$ and polynomial additional work in $M,n,s$ satisfies
\[
 Z_C(X)\ge Z_B(X)^2-2/M\qquad\text{for every }X .
\]
In particular $\Delta(C,\ell)\ge(a_B-2/M)/2$.
\end{thm}
\begin{proof}
If the first $n-1$ slices are dependent, output zero. Indeed two equal slices make \eqref{eq:H} vanish by pairing the assignments to those slices, and multilinearity then gives vanishing on dependent tuples.

Otherwise put $U=X_1$ and fix the first coordinate $p$ with $U_p\ne0$. Write $Y=W+\beta U$, where $W_p=0$. The uniform last slice gives independent uniform $W$ in this hyperplane and $\beta$ in $K$. The target sign is $\chi(W)=(-1)^{\ell(H(X,W))}$ by alternation. This sign is an additive character in $W$.

Partition the $\beta$ coordinates into blocks $D$ of size $M$ by fixing all but the last $\log_2 M$ bits. For each block put
\[
 g_D(W)=\frac1M\sum_{u\in D}(-1)^{B(X,W+uU)},\qquad
 f_D(W)=g_D(W)\chi(W).
\]
Choose $L_0=M+1$ distinct nonzero scalars $c_i$. For the block of the input compute the rational number
\[
 A_D(W)=\frac{1}{L_0(L_0-1)}
 \sum_{i\ne j}
 g_D\left(\frac{c_i W}{c_i+c_j}\right)
 g_D\left(\frac{c_j W}{c_i+c_j}\right).
\]
This lies in $[-1,1]$ and uses no target values. Order $D$ lexicographically. Output zero on its first $\operatorname{round}(M(1+A_D(W))/2)$ positions and one on the others, resolving ties deterministically. At fixed $W,D$ the conditional output sign mean differs from $A_D(W)$ by at most $1/M$.

The arguments in each product sum to $W$. Hence multiplying by $\chi(W)$ replaces the two $g_D$ factors by $f_D$. In the expectation for each pair separately substitute $W=(c_i+c_j)R$. This is a bijection of the hyperplane. Including the diagonal and subtracting it gives
\[
 \E_W \chi(W) A_D(W)
 =\frac{L_0\,\E_R\left[\left(L_0^{-1}\sum_i f_D(c_iR)\right)^2\right]
             -\E_R f_D(R)^2}{L_0-1}
 \ge \big(\E_R f_D(R)\big)^2-\frac1M .
\]
The inequality uses Jensen's inequality, uniformity of $c_iR$ and $|f_D|\le1$. Average over the blocks and apply Jensen's inequality again. The mean of $\E_R f_D(R)$ over the blocks equals $Z_B(X)$. The rounding cost supplies the remaining $1/M$. Computing two block means for each ordered pair gives the call bound.
\end{proof}

\begin{cor}
In the deterministic prediction condition of Theorem~\ref{thm:univ}, one may replace inverse-polynomial signed advantage by an inverse-polynomial lower bound on $a_B$.
\end{cor}
\begin{proof}
Jensen gives $a_B\ge4\Delta(B,\ell)^2$. Conversely, given $a_B\ge1/P$ choose the least power of two $M\ge4P$ for an integer polynomial upper bound $P\ge1$ on the reciprocal. Then the new advantage is at least $1/(4P)$, and the field-size condition holds eventually throughout the regime.
\end{proof}

These implications leave a concrete question. Can a polynomial-time procedure with ordinary tensor isomorphism decisions achieve inverse-polynomial mean squared conditional correlation on unrestricted uniform cubes? An affirmative answer would have the consequence in Corollary~\ref{cor:ti}.

\end{document}